\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=1.02in,bottom=1.02in,headheight=23pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage{microtype,graphicx,tikz,booktabs,enumitem,xcolor,titlesec,fancyhdr,caption}
\definecolor{ink}{HTML}{143A4C}
\definecolor{wave}{HTML}{066662}
\definecolor{rust}{HTML}{A34128}
\definecolor{gold}{HTML}{8A6A00}
\definecolor{dim}{HTML}{4D616B}
\usepackage[colorlinks=true,linkcolor=wave,citecolor=wave,urlcolor=wave,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=2pt,topsep=3pt,leftmargin=2.2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{rust}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{5pt}
\newtheoremstyle{tidy}{7pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{tidy}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathcal T}
\newcommand{\br}[1]{\langle #1\rangle}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lead}[1]{\par\addvspace{3pt plus 1pt}\noindent{\bfseries\color{ink}#1.}\enspace}
\DeclareCaptionLabelSeparator{gap}{.\enspace}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{wave}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[R]{\small\color{dim}\thepage}}
\newcommand{\front}[2]{%
\thispagestyle{first}
\noindent{\sffamily\footnotesize\bfseries\color{wave}LEARNED RESPONSE LABS}\par
\vspace{6pt}\noindent{\color{ink}\fontsize{23.2}{28}\selectfont\bfseries #1\par}
\vspace{3pt}\noindent{\color{ink}\large #2\par}
\vspace{6pt}\noindent{\large Adam Guetz}\footnote{ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}. See ``A note on process'' for authorship and review status.}\hfill{\small\sffamily\color{dim}January 1, 2027}\par
\vspace{3pt}\noindent{\color{wave}\rule{\linewidth}{.65pt}}\par\vspace{4pt}}
\newcommand{\shorttitle}{How many terms of the amplitude are negative?}
\hypersetup{pdftitle={How many terms of the amplitude are negative?},pdfauthor={Adam Guetz}}

\pdftrailerid{}
\begin{document}
\front{How many terms of the\\amplitude are negative?}{Signs of the tiles inside the $m=4$ amplituhedron}

\noindent The BCFW recursion writes a tree amplitude of planar $\mathcal N=4$ super Yang--Mills theory as a sum of simple terms. Each term belongs to a piece of the amplituhedron \cite{AT}, a \emph{tile} \cite{E}. At a point inside the amplituhedron, the term of the tile that contains the point is positive. The other terms can have either sign. The sum of all terms is conjectured to be positive everywhere inside, after large cancellations \cite{AHT}.

How many terms are negative? For eight particles and $k=2$ the recursion gives $20$ terms. Which terms are negative depends on the point, and on the way in which the recursion is used. But there are always $8$ of them.

\begin{theorem}\label{thm:main}
Let $k\ge1$ and $n\ge k+4$, and let
\[
M(k,n)=\frac1{n-3}\binom{n-3}{k}\binom{n-3}{k+1},\qquad (1-y)^k(1+y)^{n-4-k}=\sum_i c_i\,y^i .
\]
Every tiling of the $m=4$ amplituhedron by BCFW cells has $M(k,n)$ terms. At a general point of the amplituhedron exactly
\[
\tfrac12\bigl(M(k,n)-c_k^2+c_{k-1}c_{k+1}\bigr)
\]
of them are negative, and all others are positive.
\end{theorem}

\begin{table}[b]
\centering\small
\begin{tabular}{@{}r@{\qquad}cccccccc@{}}
\toprule
&$n=5$&$6$&$7$&$8$&$9$&$10$&$11$&$12$\\\midrule
$k=1$&0 of 1&1 of 3&2 of 6&3 of 10&4 of 15&5 of 21&6 of 28&7 of 36\\
$2$&&0 of 1&2 of 6&8 of 20&22 of 50&48 of 105&90 of 196&152 of 336\\
$3$&&&0 of 1&3 of 10&22 of 50&83 of 175&236 of 490&570 of 1176\\
$4$&&&&0 of 1&4 of 15&48 of 105&236 of 490&864 of 1764\\\bottomrule
\end{tabular}
\caption{Negative terms at a general point inside the amplituhedron, and all terms. The numbers for $k$ and $n-4-k$ are the same.}\label{tab:first}
\end{table}

The first sentence is \cite[Theorem~1]{HMT}. As there, it is enough that the cells tile the amplituhedron for all $Z$ in some open set, and ``general'' means that $Z$ and the point lie outside of some algebraic subset of smaller dimension. Table~\ref{tab:first} has the first cases. For $k=1$ there are $n-5$ negative terms, and for $k=2$ there are $\frac23(n-6)\bigl((n-6)^2+2\bigr)$. The positive terms are always in the majority, by Newton's inequalities. If $k$ is fixed and $n$ grows, nearly all terms are positive. For $n=2k+4$ and large $k$ nearly half of them are negative. Formulas that do not come from tilings cannot do better:

\begin{corollary}\label{cor:fewest}
At a general point of the amplituhedron let $L(F)=\sum_ic_iF(V_i)$ be any formula for the superamplitude, as explained in Section~\textup{\ref{sec:form}}, with real $k$-planes $V_i$ and real numbers $c_i$. Then at least as many $c_i$ are negative as in Theorem~\textup{\ref{thm:main}}. So for $0<k<n-4$ there is no such formula with only positive terms.
\end{corollary}

\lead{The smallest example} Let $k=1$ and $n=6$. The amplituhedron is a polytope of dimension four with the vertices $1,\dots,6$. Its triangles $135$ and $246$ meet in one point. One tiling consists of three simplices. They leave out the vertex $2$, $4$ or $6$. Figure~\ref{fig:six} shows the points in the triangle $246$. One of the three terms is always negative. If the point crosses a line in the figure, two terms become infinite and change their signs. One of them was negative before, and the other one is negative afterwards.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.06]
\coordinate (O) at (0,0);
\coordinate (B) at (90:2); \coordinate (D) at (-30:2); \coordinate (F) at (210:2);
\coordinate (BD) at (30:1); \coordinate (DF) at (-90:1); \coordinate (BF) at (150:1);
\foreach \p/\q/\c in {B/BD/rust,D/BD/wave,D/DF/gold,F/DF/rust,F/BF/wave,B/BF/gold}
  \fill[\c,opacity=.15] (O)--(\p)--(\q)--cycle;
\draw[ink,line width=.9pt] (B)--(D)--(F)--cycle;
\foreach \p in {B,D,F} \draw[ink,line width=.9pt] (O)--(\p);
\foreach \q in {BD,DF,BF} \draw[dim,line width=.7pt,dashed] (O)--(\q);
\fill[ink] (O) circle (1.6pt);
\node[ink] at (90:2.24) {\small$2$}; \node[ink] at (-30:2.27) {\small$4$}; \node[ink] at (210:2.27) {\small$6$};
\foreach \a/\t/\c in {64/4/rust,-4/2/wave,-56/6/gold,-124/4/rust,184/2/wave,116/6/gold}
  \node[\c] at (\a:.98) {\bfseries\sffamily\t};
\end{tikzpicture}
\caption{The triangle $246$ inside the four-dimensional polytope with six vertices. The dot is the point where it meets the triangle $135$. The solid lines are the borders of the three tiles, and the dashed lines continue them. The number in each part tells which term is negative: $4$ stands for the simplex without vertex $4$. Write the point as $a_2Z_2+a_4Z_4+a_6Z_6$, scaled such that $a_2=a_4=a_6$ at the dot. Then the negative term leaves out the vertex with the middle coefficient.}\label{fig:six}
\end{figure}

\lead{The idea} At a given point each tile has a $k$-plane $V$ in a space of dimension $n-4$, and a number $J$. Let $F$ be a polynomial of degree four in the minors of $V$. Then the sum of $F(V)/J$ over the tiles is the same for all tilings \cite{HMT}. Take $F=pq$ with two quadratic polynomials $p$ and $q$ in the minors. Then the sum becomes a symmetric bilinear form $B(p,q)$. Each tile contributes one square, with the sign of its term. There are as many tiles as linearly independent $p$. So by Sylvester's law of inertia the number of negative terms is the number of negative squares of $B$, for every tiling. This was already noticed in \cite{HMT}, but it does not tell us the number.

To find it, we move the point. A single term becomes infinite at many places inside the amplituhedron, its spurious poles. The form $B$ does not. It becomes infinite or degenerate only at the \emph{walls}, where one of the brackets $\br{i\,i{+}1\,l\,l{+}1}$ is zero (Section~\ref{sec:walls}), and there are no walls inside. So the number is the same at all general points, and we may count at any of them. We choose points for which the recursion leads to smaller problems of the same kind, with signs that we know (Sections~\ref{sec:inside} and~\ref{sec:special}). This gives a recursion for the number, and Section~\ref{sec:formula} solves it.

\section{The form behind the signs}\label{sec:form}

Let $z$ be a real $4\times n$ matrix of rank four with the columns $z_1,\dots,z_n$, and $\br{abcd}=\det(z_a,z_b,z_c,z_d)$. The vectors $u\in\R^n$ with $\sum u_iz_i=0$ form a space $U(z)$ of dimension $n-4$. Let $Q_k(z)$ be the space of quadratic forms on $\Gr(k,U(z))$, that is, of homogeneous polynomials of degree two in the $k\times k$ minors of a $k$-plane $V\subset U(z)$. Its dimension is $M(k,n)$. We also put $Q_0=\R$ and $M(0,n)=1$ for $n\ge3$, and $M(k,n)=0$ for $k>\max(n-4,0)$.

\lead{Terms} Let $Z$ be a real $(k+4)\times n$ matrix with positive maximal minors, and $V$ a point of $\Gr_{\ge0}(k,n)$, given by a matrix with nonnegative minors. Then $Y=VZ\tr$ is a point of the amplituhedron. Let $z_i$ be the image of the column $Z_i$ in the quotient of $\R^{k+4}$ by the row space of $Y$, in coordinates with $\br{abcd}=\det(Y,Z_a,Z_b,Z_c,Z_d)$. So each point $Y$ gives a matrix $z$.

Let $S$ be a BCFW cell of dimension $4k$. For general $z$ its Zariski closure contains exactly one plane $V_S(z)\subset U(z)$. Let $J_S(z)$ be the determinant of the derivative of $V\mapsto Vz\tr$ along $S$ at this plane, measured with the canonical form of $S$. Another basis of $V_S(z)$ multiplies it by a fourth power. Its sign is chosen such that $J_S(z)>0$ if $Y$ lies in the tile of $S$. The \emph{term} of $S$ at $Y$ is $1/J_S(z)$. This is the value of the canonical form of the tile, in suitable coordinates. All this is explained in \cite[Section~1]{HMT}. We use $V_S(z)$ and $J_S(z)$ for all general real matrices $z$, also if they do not belong to a point of the amplituhedron.

\lead{One form for all tilings} Let $\T$ be a tiling by BCFW cells. For a quartic form $F$ on $\Gr(k,U(z))$, of degree four in the minors, put $L(F)=\sum_{S\in\T}F(V_S(z))/J_S(z)$. This is the same for all tilings \cite[Proposition~3]{HMT}. If $F$ is a product of four minors, $L(F)$ is a component of the N$^k$MHV superamplitude, divided by the MHV amplitude. A \emph{formula} as in Corollary~\ref{cor:fewest} computes $L(F)$ for all quartic forms $F$, from the values of $F$ at finitely many planes $V_i\subset U(z)$.

For $p,q\in Q_k(z)$ let $B_z(p,q)=L(pq)$. For a plane $V$ let $[V]$ be the linear function $p\mapsto p(V)$ on $Q_k(z)$. Then
\begin{equation}\label{eq:B}
B_z=\sum_{S\in\T}\frac1{J_S(z)}\,[V_S(z)]\otimes[V_S(z)] .
\end{equation}
For general $z$ the form $B_z$ is not degenerate, there are $M(k,n)$ tiles, and the functions $[V_S(z)]$ are a basis of the dual space of $Q_k(z)$ \cite[Theorem~1 and Propositions~5 and~12]{HMT}. So \eqref{eq:B} writes $B_z$ as a sum of independent squares. Let $\sigma_k(z)$ be the \emph{signature} of $B_z$, the number of its positive squares minus the number of its negative squares. By Sylvester's law of inertia
\[
\#\{S\in\T:J_S(z)>0\}-\#\{S\in\T:J_S(z)<0\}=\sigma_k(z)
\]
for every tiling $\T$ by BCFW cells. For $k=0$ we put $B_z=1$ and $\sigma_0=1$.

The signature does not change if we multiply columns of $z$ by numbers different from $0$, or if we turn $z$ into $(z_2,\dots,z_n,z_1)$. Indeed, if a column of $z$ is multiplied by a number, the same column of $V_S(z)$ is divided by it, and if $z$ is turned, so is $V_S(z)$. Turned BCFW cells are BCFW cells, and $J_S(z)$ stays the same \cite[proof of Proposition~9]{HMT}.

\lead{The recursion} Let $n\ge5$ and $z'=(z_1,\dots,z_{n-1})$. For $2\le m\le n-3$ let
\[
\begin{gathered}
b_1=\br{m{+}1\,n{-}1\,n\,1},\qquad b_2=\br{m\,n{-}1\,n\,1},\\
b_3=\br{m\,m{+}1\,n\,1},\qquad b_4=\br{m\,m{+}1\,n{-}1\,1},\qquad b_5=\br{m\,m{+}1\,n{-}1\,n},
\end{gathered}
\]
so that $b_1z_m-b_2z_{m+1}+b_3z_{n-1}-b_4z_n+b_5z_1=0$, and let
\begin{gather*}
E_m=b_1b_2b_3b_4b_5,\qquad A_m=b_1z_m-b_2z_{m+1},\qquad W_m=b_3z_{n-1}-b_4z_n,\\
L_m=(z_1,\dots,z_m,A_m),\qquad R_m=(A_m,z_{m+1},\dots,z_{n-1},W_m).
\end{gather*}
As points of projective space, $A_m$ is the intersection of the line $(m\,m{+}1)$ with the plane $(n{-}1\,n\,1)$, and $W_m$ is the intersection of the line $(n{-}1\,n)$ with the plane $(1\,m\,m{+}1)$. For general $z$
\begin{equation}\label{eq:split}
B_z=\iota(B_{z'})+\sum_{m=2}^{n-3}\frac1{E_m}\sum_{a+b=k-1}\iota_{m,a}\bigl(B_{L_m}\otimes B_{R_m}\bigr),
\end{equation}
where $a$ and $b$ are the levels of the forms $B_{L_m}$ and $B_{R_m}$. Here $\iota$ and $\iota_{m,a}$ are linear maps between the dual spaces. The map $\iota$ adds a zero column to $V$. The map $\iota_{m,a}$ takes $[V']\otimes[V'']$ to $[V]$, where $V$ is spanned by the relation between the five vectors above, and by the relations $V'$ between the columns of $L_m$ and $V''$ between the columns of $R_m$, written as relations between $z_1,\dots,z_n$. These maps are polynomial in $z$, and the dual space of $Q_k(z)$ is the direct sum of their images. This is \cite[Proposition~13]{HMT}, turned by one step. So the signatures satisfy
\begin{equation}\label{eq:rec}
\sigma_k(z)=\sigma_k(z')+\sum_{m=2}^{n-3}\sgn(E_m)\sum_{a+b=k-1}\sigma_a(L_m)\,\sigma_b(R_m).
\end{equation}

\section{The count changes only at walls}\label{sec:walls}

An \emph{edge} is a pair of neighbours $i,i{+}1$ in the cyclic order of $1,\dots,n$. A \emph{wall} $H$ is a pair of edges $\{i,i{+}1\}$ and $\{l,l{+}1\}$ without a common element, with the polynomial $D_H=\br{i\,i{+}1\,l\,l{+}1}$. In physics these are the poles of the propagators. Let $\Omega(n)$ be the set of all real $4\times n$ matrices $z$ with $D_H(z)\neq0$ for all walls $H$.

\begin{proposition}\label{prop:walls}
The form $B_z$ extends continuously to all $z\in\Omega(n)$, and it is not degenerate there. So its signature $\sigma_k(z)$ is constant on every connected component of $\Omega(n)$.
\end{proposition}

\begin{proof}
\emph{Coordinates.} Let $r=n-4$ and $k\ge1$. Choose four indices. Where their bracket is not zero, $U(z)$ has a basis whose entries are rational functions of $z$ with only this bracket in the denominator, and whose maximal minors are the complementary minors of $z$, up to the usual signs. Any two such bases differ by a matrix of determinant one. In such a basis $B_z$ becomes a symmetric matrix $b(z)$ of rational functions, of size $M(k,n)$, and $\det b(z)$ does not depend on the choices.

\emph{Poles.} An irreducible polynomial $P$ is a \emph{pole} if it divides a denominator of $b(z)$ for four indices whose bracket is not $P$. This does not depend on the indices. We show by induction on $n$ that all poles are walls. By \eqref{eq:split} and by induction a pole $P$ divides some $E_m$, or a wall of $z'$, $L_m$ or $R_m$. (If $P$ divides all brackets of one of these lists, it divides its walls.) The walls with $A_m$ or $W_m$ are
\begin{gather*}
\br{i\,i{+}1\,m\,A_m}=-b_2\br{i\,i{+}1\,m\,m{+}1},\qquad \br{A_m\,m{+}1\,i\,i{+}1}=b_1\br{m\,m{+}1\,i\,i{+}1},\\
\br{i\,i{+}1\,n{-}1\,W_m}=-b_4\br{i\,i{+}1\,n{-}1\,n},\qquad \br{A_m\,m{+}1\,n{-}1\,W_m}=-b_1b_4b_5,\\
\br{i\,i{+}1\,A_m\,1}=G_{i,m},\qquad \br{i\,i{+}1\,W_m\,A_m}=b_5\,G_{i,m},
\end{gather*}
with
\begin{equation}\label{eq:G}
G_{i,m}=\br{m{+}1\,n{-}1\,n\,1}\br{i\,i{+}1\,m\,1}-\br{m\,n{-}1\,n\,1}\br{i\,i{+}1\,m{+}1\,1}.
\end{equation}
The equation $G_{i,m}=0$ says that the lines $(i\,i{+}1)$, $(m\,m{+}1)$ and $(n{-}1\,n)$, seen from $z_1$, meet in one point. If two of these lines have a common column, $G_{i,m}$ is a product of two brackets with $z_1$. Otherwise it has degree two in $z_1$ and degree one in six other columns, and it is irreducible: two factors would be brackets with three of the six columns each, but $G_{i,m}$ only changes its sign if we exchange the two columns of one line. The remaining walls of $z'$, $L_m$ and $R_m$ are walls of $z$ or brackets $\br{i\,i{+}1\,n{-}1\,1}$.

So $P$ is a wall of $z$, or a bracket that contains $z_1$, or an irreducible $G_{i,m}$. We can turn the columns before we use the recursion, and $B_z$ stays the same. So this is true with any other column in the place of $z_1$. Suppose that $P$ is not a wall. If $P$ is a bracket, it contains every column. This is impossible, because $n\ge5$. So $P$ has degree two in every column. This is impossible too, because an irreducible $G_{i,m}$ has degree two in only one column.

\emph{Order and rank.} Let $H$ be a wall. We turn the columns such that $D_H=\br{m\,m{+}1\,n\,1}$ with $2\le m\le n-3$. In the list above it occurs only once, as the factor $b_3$ of $E_m$. So at a general point of $D_H=0$ all terms of \eqref{eq:split} are regular except for the product $m$, which has a pole of order one. Hence $D_H\,b(z)$ is regular there, and its rank on $D_H=0$ is at most
\[
r_H=\sum_{a+b=k-1}M(a,m+1)\,M(b,n-m+1).
\]
So its determinant vanishes on $D_H=0$ to the order $M(k,n)-r_H$ at least. Therefore $\det b(z)$ has a pole of order at most $r_H$ on $D_H=0$, and the product of $\det b(z)$ and all $D_H^{\,r_H}$ is a polynomial in $z$.

\emph{Degree.} This polynomial is constant. To see this, multiply $z$ by a number $t\ne0$. Then all $J_S$ are multiplied by $t^{4k}$, and the maximal minors of the basis of $U(z)$ by $t^4$. A matrix $g$ acts on the quadratic forms, which have degree $2k$ in the $r$ coordinates, with the determinant $\det(g)^{2kM(k,n)/r}$. So $\det b(z)$ is multiplied by $t^{-d}$ with
\[
d=4k\,M(k,n)+4\cdot\frac{4k\,M(k,n)}r=\frac{4kn}{n-4}\,M(k,n).
\]
On the other hand, \eqref{eq:split} gives $M(k,n)=M(k,n-1)+\sum_{m=2}^{n-3}\sum_{a+b=k-1}M(a,m+1)M(b,n-m+1)$. With the wall $\br{n{-}2\,n{-}1\,n\,1}$, which has $r_H=M(k-1,n-1)$, the exponents of the walls with the edge $\{n,1\}$ add up to
\[
M(k,n)-M(k,n-1)+M(k-1,n-1)=\frac{2k}{n-4}\,M(k,n).
\]
This holds for each of the $n$ edges, and every wall has two edges. So $\sum_Hr_H=\frac{kn}{n-4}M(k,n)=\frac d4$. As each $D_H$ has degree four, the polynomial has degree zero. It is not $0$, because $B_z$ is not degenerate for general $z$. So
\begin{equation}\label{eq:det}
\det b(z)=c\,\prod_HD_H(z)^{-r_H},\qquad c\neq0.
\end{equation}

\emph{Conclusion.} At each point of $\Omega(n)$ some bracket is not zero. With its four indices $b(z)$ is continuous near this point, and its determinant is not zero. So no eigenvalue changes its sign.
\end{proof}

\section{Inside}\label{sec:inside}

Let $0\le j\le n-4$. Take a real $j\times n$ matrix $C$ and a real $(j+4)\times n$ matrix $Z$, both with positive maximal minors. Let $z_i$ be the image of the column $Z_i$ in the quotient of $\R^{j+4}$ by the row space of $CZ\tr$, in coordinates with $\br{abcd}=\det(CZ\tr,Z_a,Z_b,Z_c,Z_d)$. These matrices $z$ are \emph{inside at level $j$}. Let $I_j(n)$ be the set of all of them. For $j=k$ they belong to points of the amplituhedron. For $j=0$ they are the matrices with positive maximal minors.

By Cauchy and Binet $\br{abcd}$ is the sum of $\Delta_K(C)\det(Z_K,Z_a,Z_b,Z_c,Z_d)$ over all $j$-sets $K$. A pair of neighbours can be moved past other columns without a change of sign, and $Z_1$ has to pass $j+3$ columns. So in $I_j(n)$
\begin{equation}\label{eq:signs}
\br{i\,i{+}1\,l\,l{+}1}>0\quad(1\le i<i+1<l<n),\qquad (-1)^{j+1}\br{l\,l{+}1\,n\,1}>0\quad(2\le l\le n-2).
\end{equation}
So there are no walls inside, and $I_j(n)\subset\Omega(n)$. The set $I_j(n)$ is connected, because the sets of all $C$ and of all $Z$ are connected \cite{Pos}, and the coordinates can be changed by a matrix of determinant one. Let $\Omega_j(n)$ be the connected component of $\Omega(n)$ that contains $I_j(n)$. The signs \eqref{eq:signs} are the same in all of $\Omega_j(n)$.

\begin{theorem}\label{thm:level}
Let $0\le j\le n-4$ and $k\ge0$. Let $x_1,\dots,x_{n-4}$ be signs, $j$ of them $-1$, and let $e_i$ be their elementary symmetric functions. Then $\sigma_k(z)=e_k^2-e_{k-1}e_{k+1}$ for all $z\in\Omega_j(n)$.
\end{theorem}

Theorem~\ref{thm:main} is the case $j=k$, because $\sum e_iy^i=(1-y)^j(1+y)^{n-4-j}$. We need the other $j$ too, because the recursion leads to them. For $j=0$ all terms are positive, as in \cite[Proposition~9]{HMT}. A general point $Y=VZ\tr$ of the amplituhedron is a limit of points for which all minors of $V$ are positive, and it lies on no wall. So its matrix $z$ belongs to $\Omega_k(n)$.

We need a way to add a column. In the lemma $\br{n{-}2\,n{-}1\,w\,1}$ stands for $\det(z_{n-2},z_{n-1},w,z_1)$, and so on.

\begin{lemma}\label{lem:column}
Let $n\ge5$, $z'=(z_1,\dots,z_{n-1})\in\Omega_j(n-1)$ and $s=\pm1$. Let $j^+=j$ if $s=1$, and $j^+=j+1$ if $s=-1$. Let $w\in\R^4$ be a vector with
\begin{equation}\label{eq:w}
(-1)^{j^++1}\br{n{-}2\,n{-}1\,w\,1}>0\qquad\text{and}\qquad\br{n{-}1\,w\,1\,2}>0 .
\end{equation}
Then $\bigl(z_1,\dots,z_{n-1},\,s\,z_{n-1}+(-1)^{j+1}z_1+\varepsilon w\bigr)\in\Omega_{j^+}(n)$ for all small $\varepsilon>0$. If $z'$ and $w$ move a little, the same bound for $\varepsilon$ is still good enough.
\end{lemma}

\begin{proof}
Let $z_n$ be the new column. The walls of the new matrix that are not walls of $z'$ are
\begin{align*}
\br{i\,i{+}1\,n{-}1\,n}&=(-1)^{j+1}\br{i\,i{+}1\,n{-}1\,1}+O(\varepsilon),&\br{1\,2\,n{-}1\,n}&=\varepsilon\br{n{-}1\,w\,1\,2},\\
\br{i\,i{+}1\,n\,1}&=s\,\br{i\,i{+}1\,n{-}1\,1}+O(\varepsilon),&\br{n{-}2\,n{-}1\,n\,1}&=\varepsilon\br{n{-}2\,n{-}1\,w\,1}
\end{align*}
with $2\le i\le n-3$. By \eqref{eq:signs} for $z'$ and by \eqref{eq:w} none of them is zero for small $\varepsilon$, and one bound for $\varepsilon$ is good for all pairs near $(z',w)$. Let $X$ be the set of all pairs $(z',w)$ that satisfy the conditions of the lemma. It is open. It is also connected: for fixed $z'$ the vectors $w$ form a convex set, and by \eqref{eq:signs} this set contains $(-1)^{j^+}z_2-z_{n-2}$. So any two points of $X$ are joined by a path, and one bound for $\varepsilon$ works along the whole path. Hence all matrices in the lemma lie in the same component of $\Omega(n)$, and it is enough to find one pair $(z',w)$ for which they lie in $\Omega_{j^+}(n)$.

\emph{The case $s=1$.} Let $Z$ be a $(j+4)\times n$ matrix and $C'$ a $j\times(n-1)$ matrix, both with positive maximal minors. Let $z'$ and $w$ be the images of the first $n-1$ columns and of the last column of $Z$ modulo the rows of $C'\,(Z_1,\dots,Z_{n-1})\tr$. By Cauchy and Binet, $z'\in I_j(n-1)$ and \eqref{eq:w} holds. If we replace $Z_n$ by $Z_{n-1}+(-1)^{j+1}Z_1+\varepsilon Z_n$, the maximal minors of $Z$ stay positive, because $Z_1$ passes $j+3$ columns. With $C=(C',0)$ this gives the matrix of the lemma. It is a limit of points of $I_j(n)$, because $(C',0)$ is a limit of matrices with positive maximal minors. For small $\varepsilon$ it also lies in $\Omega(n)$. So it lies in $\Omega_j(n)$.

\emph{The case $s=-1$.} Choose $C'$ and $v'$ such that $C'$ and $\binom{C'}{v'}$ have positive maximal minors, with $n-1$ columns and $j$ and $j+1$ rows. Choose $Z'$ and $u$ in the same way, with $j+4$ and $j+5$ rows. The powers of $n-1$ increasing numbers are an example. (If $n-1=j+4$, any row $u$ will do.) Let $z'\in I_j(n-1)$ be the matrix of $C'$ and $Z'$. Let $v=((-1)^j,0,\dots,0,1)+\varepsilon v'$ and
\[
C=\begin{pmatrix}C'&0\\v&1\end{pmatrix},\qquad Z=\begin{pmatrix}Z'&-\sum_{i<n}v_iZ'_i\\\eta u&1\end{pmatrix}.
\]
All maximal minors of $C$ are positive. For $Z$ this is true if $\eta>0$ is small. The rows of $CZ\tr$ are $(C'(Z')\tr,*)$ and $(0,\,1+\eta\sum v_iu_i)$. So modulo these rows the first $n-1$ columns of $Z$ give $z'$, up to a positive factor in all brackets, and the last column gives
\[
-\sum_{i<n}v_iz_i=-z_{n-1}+(-1)^{j+1}z_1+\varepsilon w,\qquad w=-\sum_{i<n}v'_iz_i .
\]
This matrix is in $I_{j+1}(n)$ for every small $\varepsilon>0$, and $w$ does not depend on $\varepsilon$. So \eqref{eq:signs} holds for it, and this gives \eqref{eq:w}.
\end{proof}

\section{Special points}\label{sec:special}

Let $x=(x_1,\dots,x_r)$ be a list of $r=n-4$ signs, and let $j_i$ be the number of $-1$ among $x_1,\dots,x_{i-4}$. We start with four columns with $\br{1234}>0$. Then for $i=5,\dots,n$ we put
\begin{equation}\label{eq:special}
z_i=x_{i-4}\,z_{i-1}+(-1)^{j_{i-1}+1}z_1+\varepsilon_iw_i,\qquad w_i=(-1)^{j_i}z_2-\delta_iz_{i-2},
\end{equation}
with positive numbers $\delta_5,\varepsilon_5,\delta_6,\varepsilon_6,\dots,\delta_n,\varepsilon_n$. We choose them in this order, and each of them small enough, depending on the numbers before it. Only finitely many conditions are needed. For $w=w_i$ the two numbers in \eqref{eq:w} are $\br{1\,2\,i{-}2\,i{-}1}$ and $\delta_i\br{1\,2\,i{-}2\,i{-}1}$. They are positive by \eqref{eq:signs}. So by Lemma~\ref{lem:column} $(z_1,\dots,z_i)\in\Omega_{j_i}(i)$ for all $i$, and $z\in\Omega_{j_n}(n)$.

By \eqref{eq:special} $\br{1\,2\,q\,p}=x_{p-4}\br{1\,2\,q\,p{-}1}-\varepsilon_p\delta_p\br{1\,2\,q\,p{-}2}$. So for $3\le q<p\le n$ the bracket $\br{1\,2\,q\,p}$ is not zero, and
\begin{equation}\label{eq:twelve}
\sgn\br{1\,2\,q\,p}=x_{q-2}x_{q-1}\cdots x_{p-4},
\end{equation}
where the product is $1$ for $q=p-1$.

\begin{lemma}\label{lem:lists}
Let $3\le m\le p-2\le n-2$. Let $A=z_{m+1}-\kappa z_m$ be the point of the line $(m\,m{+}1)$ in the plane $(1\,2\,p)$, so $\kappa=\br{1\,2\,m{+}1\,p}/\br{1\,2\,m\,p}$.
\begin{enumerate}
\item $(z_1,\dots,z_m,A)\in\Omega_{j_{m+1}}(m+1)$.
\item For one of the signs $f=\pm1$ the list $\bigl((-1)^{j_{m+2}}z_1,\,fA,\,z_{m+1},\dots,z_p\bigr)$ lies in $\Omega_h(p-m+2)$, where $h=j_p-j_{m+2}$ is the number of $-1$ among $x_{m-1},\dots,x_{p-4}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We fix $m$ and use induction on $p$. Let $p=m+2$. By \eqref{eq:special} $\kappa=x_{m-2}\,\varepsilon_p\delta_p$. So $A$ is as close to $z_{m+1}$ as we like, and (i) follows from $(z_1,\dots,z_{m+1})\in\Omega_{j_{m+1}}(m+1)$. The list in (ii) has four columns, and $\br{1\,A\,m{+}1\,m{+}2}=-\kappa\br{1\,m\,m{+}1\,m{+}2}=\pm\kappa\varepsilon_p\br{1\,2\,m\,m{+}1}\neq0$. So for one sign $f$ its determinant is positive, and $h=0$.

Now we go from $p$ to $p+1$. Let $A'$ be the new point on the line $(m\,m{+}1)$. If $\varepsilon_{p+1}$ tends to $0$, then $z_{p+1}$ tends to $x_{p-3}z_p\pm z_1$, and $A'$ tends to $A$. So (i) stays true if $\varepsilon_{p+1}$ is small. For (ii) let $y=\bigl((-1)^{j_{m+2}}z_1,fA',z_{m+1},\dots,z_p\bigr)$. For small $\varepsilon_{p+1}$ this list lies in $\Omega_h(p-m+2)$ by induction. We want to add $z_{p+1}$ with Lemma~\ref{lem:column}, for $s=x_{p-3}$ and $w=w_{p+1}$. Three things have to be checked. First, $(-1)^{h+1}y_1=(-1)^{j_p+1}z_1$, as in \eqref{eq:special}. Second, the new level is $h^+=j_{p+1}-j_{m+2}$, so the first number in \eqref{eq:w} is $(-1)^{j_{p+1}+1}\br{p{-}1\,p\,w\,1}$, which is positive as before. Third, if $\varepsilon_{p+1}$ tends to $0$, the second number in \eqref{eq:w} tends to
\[
\br{p\,w\,y_1\,fA}=\delta_{p+1}\br{p{-}1\,p\,y_1\,fA}=\delta_{p+1}\br{y_1\,fA\,p{-}1\,p},
\]
because $A$ lies in the plane $(1\,2\,p)$. This is positive by \eqref{eq:signs} for the list with $A$. So the lemma can be used, with one bound for $\varepsilon$ for all $A'$ near $A$.
\end{proof}

All special points for $x$ lie in $\Omega_{j_n}(n)$. So by Proposition~\ref{prop:walls} the number $\sigma_k(z)$ depends only on $k$ and $x$. We call it $S_k(x_1,\dots,x_r)$. So $S_0=1$ for every list, also for the empty one of four columns, and $S_k=0$ for $k>r$.

\begin{proposition}\label{prop:rec}
For $r\ge1$, $k\ge1$ and all signs $x_1,\dots,x_r$
\begin{multline}\label{eq:S}
S_k(x_1,\dots,x_r)=S_k(x_1,\dots,x_{r-1})+S_{k-1}(x_1,\dots,x_{r-1})\\
{}+x_r\sum_{i=1}^{r-1}x_i\sum_{a+b=k-1}S_a(x_1,\dots,x_{i-1})\,S_b(x_{i+1},\dots,x_{r-1}).
\end{multline}
\end{proposition}

\begin{proof}
We use the recursion \eqref{eq:rec} at the special point $z$.

\emph{The signs.} Let $2\le m\le n-3$. By \eqref{eq:signs} for $z$ and $z'$ the brackets $b_3$, $b_4$, $b_5$ have the signs $(-1)^{j_n+1}$, $(-1)^{j_{n-1}+1}$ and $1$. So $b_3b_4b_5$ has the sign $x_r$. For $3\le q\le n-2$ we have $\br{q\,n{-}1\,n\,1}=\varepsilon_n\br{q\,n{-}1\,w_n\,1}$, and for small $\delta_n$ this has the sign of $(-1)^{j_n}\br{q\,n{-}1\,2\,1}=(-1)^{j_n+1}\br{1\,2\,q\,n{-}1}$. So by \eqref{eq:twelve} $b_1b_2$ has the sign $x_{m-2}$ if $m\ge3$. For $m=2$ we have $b_2=-\br{1\,2\,n{-}1\,n}<0$, and $b_1$ has the sign $(-1)^{j_n+1}x_1\cdots x_{r-1}=-x_r$. Together
\[
\sgn(E_2)=1,\qquad\sgn(E_m)=x_rx_{m-2}\quad(3\le m\le n-3).
\]

\emph{The lists.} The plane $(n{-}1\,n\,1)$ contains $w_n$. If $\delta_n$ tends to $0$, it tends to the plane $(1\,2\,n{-}1)$. So the point $A_m$ tends to the point $A$ of Lemma~\ref{lem:lists} for $p=n-1$ if $m\ge3$, and to $z_2$ if $m=2$, because $\br{1\,2\,3\,n{-}1}\neq0$. If $\varepsilon_n$ tends to $0$, the line $(n{-}1\,n)$ tends to the line $(n{-}1\,1)$, and $W_m$ tends to $z_1$. So for small $\delta_n$ and $\varepsilon_n$, and up to factors of columns and turns, $R_2$ is close to $z'$, and for $m\ge3$ the lists $L_m$ and $R_m$ are close to those in Lemma~\ref{lem:lists}. So for $m\ge3$
\[
\sigma_a(L_m)=S_a(x_1,\dots,x_{m-3}),\qquad\sigma_b(R_m)=S_b(x_{m-1},\dots,x_{r-1}),
\]
and $\sigma_b(R_2)=S_b(x_1,\dots,x_{r-1})$. The list $L_2$ has three columns, so only $a=0$ contributes. With $i=m-2$ we get \eqref{eq:S}.

Equation \eqref{eq:rec} was stated for general $z$. At the special point no factor of $E_m$ is zero, and $z$, $z'$ and all lists $L_m$, $R_m$ are on no wall. So we can move $z$ a little to a general point, and nothing in \eqref{eq:rec} changes.
\end{proof}

\section{The formula}\label{sec:formula}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:level}}]
By \eqref{eq:S} all $S_k$ follow from the values for the empty list, $S_0=1$ and $S_k=0$ for $k\ge1$. So we have to show that the numbers $e_k^2-e_{k-1}e_{k+1}$ satisfy \eqref{eq:S} too. Let
\[
F(x_1,\dots,x_r)=\sum_{k\ge0}(e_k^2-e_{k-1}e_{k+1})\,t^{2k}.
\]
For a polynomial $f$ in $s$ let $\mu(f)$ be the constant term of $f(u+u^{-1})$ minus the coefficient of $u^2$. So $\mu(s^{2q+1})=0$, and $\mu(s^{2q})=\binom{2q}q-\binom{2q}{q-1}$ is the Catalan number $C_q$. As $x_i^2=1$, we have
\[
\prod_{i=1}^r\bigl(1+t^2+x_it\,(u+u^{-1})\bigr)=\prod_{i=1}^r(1+x_itu)\prod_{i=1}^r(1+x_itu^{-1})=\sum_{a,b}e_ae_b\,t^{a+b}u^{a-b}.
\]
The constant term is $\sum e_k^2t^{2k}$, and the coefficient of $u^2$ is $\sum e_{k+1}e_{k-1}t^{2k}$. Hence
\[
F(x_1,\dots,x_r)=\mu\Bigl(\prod_{i=1}^r(1+t^2+x_its)\Bigr).
\]
The recursion $C_{q+1}=\sum_{a+b=q}C_aC_b$ for the Catalan numbers says that
\[
\mu\bigl(s\,f(s)\bigr)=\mu_s\,\mu_{s'}\Bigl(\frac{f(s)-f(s')}{s-s'}\Bigr)
\]
for all powers $f=s^q$, and so for all polynomials $f$. For $f=\prod_{i<r}(1+t^2+x_its)$ the quotient is
\[
\frac{f(s)-f(s')}{s-s'}=\sum_{i=1}^{r-1}x_it\prod_{l<i}(1+t^2+x_lts)\prod_{i<l<r}(1+t^2+x_lts').
\]
So $F(x_1,\dots,x_r)=(1+t^2)\,\mu(f)+x_rt\,\mu(sf)$ is equal to
\[
(1+t^2)\,F(x_1,\dots,x_{r-1})+x_rt^2\sum_{i=1}^{r-1}x_i\,F(x_1,\dots,x_{i-1})\,F(x_{i+1},\dots,x_{r-1}).
\]
The coefficient of $t^{2k}$ is \eqref{eq:S}.
\end{proof}

\section{What follows}\label{sec:end}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:fewest}}]
The formula says $B_z=\sum c_i\,[V_i]\otimes[V_i]$. Let $N$ be the number of negative $c_i$. The quadratic forms $p$ with $p(V_i)=0$ for all these $i$ form a space of dimension at least $M(k,n)-N$, and $B_z(p,p)\ge0$ on it. So $M(k,n)-N$ is at most the number of positive squares of $B_z$, and $N$ is at least the number of negative ones. For $0<k<n-4$ this number is not zero, by the remark on traces below.
\end{proof}

For $0<k<n-4$ the same argument excludes a positive measure $\mu$ on the real $k$-planes with $L(F)=\int F\,d\mu$. For $k=1$ there is a formula with only positive terms \cite[Section~3.2]{AHT}: the canonical form is the volume of a dual polytope, and this polytope can be cut into simplices. But these terms are not values of $F$ at single planes.

\lead{The case $k=1$} For $k=1$ the amplituhedron is a cyclic polytope of dimension four with $n$ vertices. Its boundary, seen from the point, is a complete fan, and $B_z$ is the pairing in the middle degree of the cohomology ring of this fan. So the Hodge--Riemann relations of McMullen \cite{McM} and Timorin \cite{Tim} give its signature. It is $1-h_1+h_2-h_1+1$ with $h_1=n-4$ and $h_2=\binom{n-3}2$; see also \cite{MW}. This agrees with Theorem~\ref{thm:main}. The determinant of this pairing was studied by Larson, Novik and Stapledon \cite{LNS}.

\lead{A trace} Let $g$ be a diagonal matrix with $n-4-j$ entries $1$ and $j$ entries $-1$. By the Jacobi--Trudi formula the number $e_k^2-e_{k-1}e_{k+1}$ in Theorem~\ref{thm:level} is the trace of $g$ on the space of quadratic forms on $\Gr(k,\R^{n-4})$. (If $0<k<n-4$ and $0<j<n-4$, then $g$ does not act as the identity. So the trace is smaller than the dimension $M(k,n)$, and there are negative terms.) Any quadratic form on $U(z)$ with $n-4-j$ positive and $j$ negative squares induces a form on $Q_k(z)$, and the signature of the induced form is the same trace. So $B_z$ has the signature of an induced form. We do not know a direct reason.

For $m=2$ there is one. There the quartic forms are replaced by quadratic forms and the quadratic forms by linear functions of the minors. The tiling in which all triangles have the vertex $1$ \cite[Section~11.4]{PSW} shows that the form for $k$ is the $k$th exterior power of the form for $k=1$. The latter has one square for each of the triangles with the vertices $1$, $i$, $i+1$. At level $j$ exactly $j$ of these $n-2$ squares are positive. They belong to the places where the sequence $\br{12},\br{13},\dots,\br{1n}$ changes its sign. This is the description of the $m=2$ amplituhedron by sign flips \cite{AHTT,PSW}.

\lead{Other tilings} If $k\le2$ or $n-k-4\le2$, every tiling for all positive $Z$ has $M(k,n)$ tiles of degree one \cite[Theorem~2]{HMT}. Then \eqref{eq:B} is again a sum of independent squares. So Theorem~\ref{thm:main} holds for these tilings too, also if some tiles are not BCFW cells.

\lead{Checks} Five programs come with this paper. They test the statements in exact arithmetic, and the arguments do not use them. They count the terms of random BCFW tilings at random points inside, for $185$ triples $(n,k,j)$ with $n\le13$, and at the special points of Section~\ref{sec:special} for every list of at most five signs. They also test the signs and the levels in Section~\ref{sec:special}, the list of poles in Section~\ref{sec:walls}, equation \eqref{eq:det} at random points modulo a prime, the identity of Section~\ref{sec:formula}, Figure~\ref{fig:six}, and the numbers in the introduction.

\section*{A note on process}
{\small\noindent
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program.

The formula in Theorem~\ref{thm:main} was first found by computer experiments. The arguments use \cite{HMT}, a paper by the same author that has not been refereed.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.\par}

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize\color{dim}\textcopyright\ 2027 Adam Guetz. Text and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The accompanying original code is licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.\end{minipage}
\end{document}